\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,microtype,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Cyclic flats and nowhere-zero vectors in positive characteristic},
 pdfauthor={Nazeeh Abdul-Hadi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\OO}{\mathcal O}
\newcommand{\SSS}{\mathcal S}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\TT}{\mathcal T}
\newcommand{\GG}{\mathcal G}
\newcommand{\one}{\mathbf 1}
\newcommand{\Pj}{\mathbb P}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\wh}{\widehat}
\DeclareMathOperator{\Sym}{Sym}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\cl}{cl}
\DeclareMathOperator{\cyc}{cyc}
\DeclareMathOperator{\per}{per}
\newcommand{\DL}{\Omega_X^1(\log D)}
\newcommand{\dlog}{\mathrm{d}\log}
\begin{document}
\title[Cyclic flats and nowhere-zero vectors]{Cyclic flats and nowhere-zero vectors in positive characteristic}
\author{Nazeeh Abdul-Hadi}
\date{December 15, 2026}
\begin{abstract}
Let $A$ be an invertible matrix over a field of characteristic
$p\ge5$. Suppose that the matroid of the coordinate forms and the
rows of $A$ has cyclic width at most two or is fundamental transversal.
We prove that two copies of the rows of $A$ contain a square matrix
of full order with nonzero permanent. Over the prime field, any
lists of allowed input and output values of sizes $s$ and $t$,
respectively, admit a solution if $s+t\ge p+2$. We also obtain a
partition into an ordinary basis and an Alon--Tarsi
basis for lists of $p$ bases under the same matroid hypotheses.
We give a more general sufficient condition in terms of the homology of finite
complexes on the cyclic flats. The proof uses logarithmic Cartier
theory on a wonderful compactification and a calculation of toric
vector bundle cohomology. The vanishing required for arbitrary
representations remains open.
\end{abstract}
\maketitle

\section{Introduction}
The Alon--Jaeger--Tarsi problem asks whether, for every invertible
matrix $A$ over a finite field $k$ with at least four elements,
there is a vector $x$ such that all coordinates of $x$ and $Ax$ are
nonzero. We consider the stronger problem of avoiding an arbitrary
specified value in each coordinate. For a matrix of order $n$ we use the dependencies
among its $2n$ input and output forms.

For a finite list of nonzero linear forms $(L_e)_{e\in E}$, write $r(F)$
for the dimension of the span of the forms with labels in $F$.
A flat contains all labels in its span. A flat is \emph{cyclic}
if none of its labels is a coloop of the restriction, that is,
removing any one of them preserves its rank. The cyclic width is
the largest size of an antichain of cyclic flats \cite{BdM}.
A fundamental basis is a basis of labels whose intersection with
each cyclic flat spans that flat. Its existence characterizes
fundamental transversal matroids \cite{BKM}.

We first state a coefficient theorem. In the notation below
$\one_J$ is the indicator vector of $J$, $\one$ is the all-ones
vector and $[x^a]$ denotes coefficient extraction. We use the
convention that the empty determinant is one. The two index sets
record which output factors are repeated and which input
exponents are raised from one to two.

\begin{theorem}\label{intro}
Let $k$ be a field of characteristic $p\ge5$, let $n\ge1$, and
let $A\in\mathrm{GL}_n(k)$. Consider the matroid on the labels of
the forms $x_j$ and $(Ax)_j$. Suppose that it has cyclic width at
most two or admits a fundamental basis. Then there are subsets
$S,J\subseteq [n]$ with $|S|=|J|$ such that
\begin{equation}\label{pair}
 \det A_{S^c,J^c}\ne0,\qquad
 [x^{\one+\one_J}]\prod_{j=1}^n(Ax)_j^{1+\one_S(j)}\ne0.
\end{equation}
In particular two copies of the rows of $A$ contain $n$ rows
with nonzero permanent. For all $\alpha,\beta\in k^n$ there exists
$x\in k^n$ with $x_j\ne\alpha_j$ and $(Ax)_j\ne\beta_j$ for every $j$.
\end{theorem}

The permanent assertion follows directly from \eqref{pair}.
Differentiate the product once in each variable indexed by $J$.
Its coefficient at $x_1\cdots x_n$ is $2^{|J|}$ times the displayed
coefficient. Each surviving term in the product rule removes $|J|$
distinct factor occurrences and leaves a scalar times the product of $n$
rows. The squarefree coefficient of such a product is the permanent.
Affine avoidance follows from the same coefficient by multiplying
by powers of the coordinate forms, as shown in Section~2.

\subsection{Prior work}
Alon and Tarsi \cite{AT} proved the nowhere-zero statement for
nonprime fields of the specified sizes. Yu \cite{Yu} obtained a
dimension bound by permanent rank. Nagy and Pach \cite{NP} treated
large primes. Peng and Wu \cite{PW} give the homogeneous assertion
for all primes at least $37$. Their companion paper \cite{WP}
proves further finite results on affine avoidance and repeated
columns. See also \cite{AH,AH2} for arguments in small dimension
over the five-element field and restrictions on affine covers.
The doubled-matrix permanent question is due to Kahn
\cite[Conjecture~3.3]{DV}, \cite[Section~10]{Kirkup}.
DeVos \cite{DV} also formulates a stronger partition question
for a union of $p$ bases. Corollary~\ref{lists} below gives two
consequences of the weighted criterion for these problems. Transposition interchanges the
row and column formulations.

An important source for the present argument is the proof of
the Saxton--Yu conjecture in characteristic zero in Cinna Davis's
project \cite{Davis}, written by OpenAI Codex. It moves a logarithmic
volume form through a complex with prescribed boundary orders and
extracts a coefficient by a period. The local homotopies there
divide by positive integers which can vanish in characteristic $p$.
In this paper we keep track of the surviving powers divisible by
$p$ using the Cartier operator. The cost is a family of cohomology
groups on the arrangement compactification. We translate a
sufficient vanishing into a question about linear spaces attached
to cyclic flats. Our geometric inputs include Liu's
characteristic-independent theorem on logarithmic forms \cite{Liu}
and the tautological bundles of Berget, Eur, Spink and Tseng
\cite{BEST}.

\section{A criterion on cyclic flats}

Work over a field of characteristic $p>0$. The forms $L_e$ span
the dual of $k^n$, and $m=|E|$. Put
\[
 V=\{(L_e(x))_{e\in E}:x\in k^n\},\qquad U=V^\perp\subset k^E.
\]
For a subspace $Z\subset k^E$ write $Z[A]$ for its vectors supported
in $A$. All complements of subsets of $E$ are in $E$.
Let $B_e$ be integers satisfying
\begin{equation}\label{weights}
 1\le B_e\le p-1,\qquad B(E)=pn,\qquad B(A)\le pr(A)
 \quad(A\subseteq E),
\end{equation}
where $B(A)=\sum_{e\in A} B_e$. Write
\[
 c_A=r(A)-\lceil B(A)/p\rceil,\qquad
 \delta(A)=r(A)-B(A)/p .
\]
In particular $c_A=\lfloor\delta(A)\rfloor\ge0$.
For the matrix problem take weight $2$ on the rows and $p-2$
on the coordinate forms. Each list is a basis, so \eqref{weights}
holds.

\subsection{The complexes}
Write $\Gamma^i Z=(\Sym^i Z^\vee)^\vee$ for the divided power.
In the basis dual to the degree-$i$ monomials, a basis vector
has $i$ factors, counted with multiplicity. For $Z'\subseteq Z$,
the subspace having at least $h$ factors from $Z'$ is intrinsic.
Indeed it annihilates the degree-$i$ polynomials in the
$(i-h+1)$st power of the ideal of $Z'$. For $h=0$ use the whole
space, and for $h>i$ use zero.

Put $P_i=\Gamma^i U\otimes\Gamma^i V$. Define $D_i(A)\subset P_i$
using bases adapted to $U[A]$ and $V[A^c]$. Take all basis tensors
in which the factors from these two subspaces number, in total,
at least
\begin{equation}\label{count}
 i+1+c_A.
\end{equation}
Equivalently sum the tensor products of the two intrinsic filtration
spaces for all thresholds with this total. This definition also
works for $A=\varnothing,E$, giving zero in both cases.

For any collection $\mathcal P$ of nonempty proper subsets, form
the chain complex $C_i(\mathcal P)$ with degree zero $P_i$ and
degree $s\ge1$ given by
\[
 \bigoplus_{A_1\subsetneq\cdots\subsetneq A_s,\ A_j\in\mathcal P}
  D_i(A_1)\cap\cdots\cap D_i(A_s).
\]
The differential is the alternating sum of inclusions obtained
by omitting a set. The first omission has positive sign. Denote the
nonempty proper cyclic flats by $\mathcal Z$.

\begin{theorem}\label{criterion}
Suppose \eqref{weights} holds. If
\begin{equation}\label{hyp}
 H_s(C_i(\mathcal Z))=0\quad
 (0\le i\le n-2,\ 1\le s\le n-1-i),
\end{equation}
then some basis $I$ of labels satisfies
\begin{equation}\label{cert}
 [x^{(p-1)\one}]\prod_{e\in E}L_e(x)^{B_e-\one_I(e)}\ne0.
\end{equation}
\end{theorem}

In particular the product $\prod_e L_e^{B_e-1}$ lies outside
$(x_1^p,\ldots,x_n^p)$. The stronger coefficient in \eqref{cert}
also gives avoidance conditions. Suppose $B_e\ge2$ for all $e$
and let $a_e\in k$ be arbitrary. Replace every $L_e$ in
\eqref{cert} by $L_e-a_e$. The coefficient remains nonzero,
as the total degree is $(p-1)n$. On a product of sets of $p$
distinct field elements, reducing by the monic polynomial of each
set preserves this coefficient since every reduction lowers total
degree. The reduced polynomial has degree less than $p$ in each
variable, so it cannot vanish on that product. At a nonzero value
each prescribed target is avoided.

For the matrix weights take $S$ to index the rows outside $I$
and $J$ the coordinate forms in $I$. Expansion along the coordinate
forms gives the determinant condition of \eqref{pair}. Removing
their powers in \eqref{cert} gives its coefficient condition.
This also proves affine avoidance directly for $A$.

\subsection{Passing to cyclic flats}
Let $\mathcal B$ be the poset of nonempty proper subsets of $E$, ordered by inclusion.

\begin{lemma}\label{cycred}
The inclusion $C_i(\mathcal Z)\to C_i(\mathcal B)$ induces an
isomorphism on homology.
\end{lemma}
\begin{proof}
For $A\subseteq E$, put $\cl A=\{e:r(A+e)=r(A)\}$ and let
$\cyc A$ be the union of the supports of the vectors in $U[A]$.
Thus $\cyc A$ removes the coloops of the restriction to $A$.
Both maps preserve inclusions.
Adding a label in the span of $A$ leaves $V[A^c]$ unchanged,
enlarges $U[A]$ weakly and decreases $\delta(A)$. Removing a
coloop leaves $U[A]$ unchanged, enlarges $V[A^c]$ weakly and
decreases $\delta(A)$ since $B_e<p$. Consequently
\[
 D_i(A)\subseteq D_i(\cl A)\subseteq D_i(\cyc\cl A).
\]
The cyclic part of a flat is a flat, since each removed coloop
lies outside the span of the remaining labels.

We can omit sets with $D_i(A)=0$ from the complex. On the remaining
sets both maps in the display stay within the nonempty proper sets.
For clarity, if two order-preserving maps $f\le g$ both enlarge
the coefficient subspace at each set, their induced chain maps
are homotopic. For a flag of length $s$ the prism homotopy sums
the flags
\[
 f(A_1),\ldots,f(A_j),g(A_j),\ldots,g(A_s)
 \qquad (1\le j\le s)
\]
with signs $(-1)^{j-1}$ and unchanged coefficients. Repeated
entries give zero. Cancellation of the interior faces gives
$g_*-f_*$. The homotopy is zero in degree zero, where both maps
are the identity. Apply this first to the identity and closure,
then to cyclic closure and closure. Cyclic closure fixes
$\mathcal Z$, which proves the assertion.
\end{proof}

\subsection{Common bases}
\begin{proposition}\label{coord}
Assume that $U$ and $V$ have bases in which, respectively,
$U[F]$ and $V[F^c]$ are coordinate subspaces simultaneously for
all $F\in\mathcal Z$. Then $C_i(\mathcal Z)$ has zero homology in
all positive degrees for every $i\ge0$.
\end{proposition}
\begin{proof}
In the induced divided power bases the complex is the direct sum
of the complexes for individual basis tensors. Fix a tensor and
list its factors, with multiplicities, as $u_1,\ldots,u_i$ and
$v_1,\ldots,v_i$. Define a function on \emph{all} subsets by
\[
 f(A)=\delta(A)
 -\#\{a:\supp u_a\subseteq A\}
 +\#\{a:\supp v_a\cap A\ne\varnothing\}.
\]
On cyclic flats the tensor occurs exactly where $f(A)<0$, by
\eqref{count}. The function is submodular. Indeed the rank is
submodular, the weights are additive, containment of a fixed set
has supermodular indicator, and meeting a fixed set has submodular
indicator. Moreover $f(\varnothing)=f(E)=0$.

If the negative sets are nonempty, let $L$ be a global minimizer.
For any negative set $A$,
\[
 f(A\cap L)\le f(A)+f(L)-f(A\cup L)\le f(A)<0 .
\]
The order complex of the negative sets is contractible, by the
maps $A\mapsto A\cap L$ and $A\mapsto L$. Closure and then removal
of coloops preserve negativity, by the same observations as in
Lemma~\ref{cycred} applied to the supports of the individual
vectors. Thus the negative cyclic flats also have contractible
order complex. The summand for our tensor is the augmented chain
complex of this order complex, with degree shifted by one. If
there is no negative set, the summand is concentrated in degree
zero. This proves the result.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro} assuming Theorem~\ref{criterion}]
Suppose first that the cyclic width is at most two. By
Dilworth's theorem \cite{Dil}, the cyclic flats are the union of
at most two chains. For each space in Proposition~\ref{coord} we
have two flags of subspaces, which have a common adapted basis.
Indeed for increasing flags $(A_j),(B_l)$ starting at zero and
ending at the whole space, choose a basis of a complement of
\[
 (A_{j-1}\cap B_l)+(A_j\cap B_{l-1})
 \quad\text{in}\quad A_j\cap B_l
\]
at each pair of positive indices. Induction on $j+l$, using
the intersection $A_{j-1}\cap B_{l-1}$ of the two summands, proves
that the selected vectors up to $(j,l)$ form a basis of
$A_j\cap B_l$.

Now suppose $R$ is a fundamental basis. The coordinates in $R$
identify $V$ with $k^R$, and vanishing on a cyclic flat $F$ is
equivalent to vanishing on $R\cap F$. The coordinates outside $R$
identify $U$ with $k^{E\setminus R}$. For each $e\in F\setminus R$
the unique relation expressing $L_e$ in the basis $R$ is supported
on $F$. Hence $U[F]$ is also a coordinate subspace in this
identification. In both cases Proposition~\ref{coord} gives
\eqref{hyp}. The conclusions follow from Section~2.
\end{proof}

\begin{corollary}\label{lists}
Suppose that the common bases of Proposition~\ref{coord} exist.
In particular either matroid hypothesis of Theorem~\ref{intro}
suffices.
\begin{enumerate}
\item For the two bases of Theorem~\ref{intro}, one may prescribe
up to $a$ forbidden values in each input coordinate and up to $b$
in each output coordinate, for any $a,b\ge0$ with $a+b\le p-2$.
Over $\F_p$ this gives simultaneous choice from arbitrary input
and output lists of respective sizes $s,t$ with $s+t\ge p+2$.
\item Let $M$ be an $n$ by $pn$ matrix in characteristic $p$
whose columns are a union of $p$ bases. Use these columns as the
coefficient vectors of the forms. One can partition the columns
into a basis and a matrix $R$ with $(p-1)n$ columns for which
stacking $p-1$ copies of $R$ gives a square matrix of nonzero
permanent.
\end{enumerate}
\end{corollary}
\begin{proof}
For the first assertion enlarge the bounds to have $a+b=p-2$.
Assign weight $a+1$ to coordinate forms and $b+1$ to rows.
In \eqref{cert} each exponent is at least the corresponding
forbidden count. Use that many monic linear factors in the form,
placing all the forbidden values among their roots and filling
unused places arbitrarily. The top coefficient is unchanged.
The grid argument following Theorem~\ref{criterion} applies.

For the second assertion give every label weight one. The
rank bound in \eqref{weights} holds by counting in each of the
$p$ bases. Take the basis $I$ of \eqref{cert} and let $R$
consist of its complementary columns. Each assignment of the
linear factors of the corresponding product to the exponents
$(p-1)\one$ occurs $\big((p-1)!\big)^n$ times in the permanent of the
stacked matrix. This factor is a unit, proving the claim.
\end{proof}

The second conclusion is the strong Alon--Tarsi basis property
of DeVos \cite[Conjecture~3.4]{DV} for these representations.
It implies the corresponding existence question of Alon, Linial
and Meshulam \cite[Conjecture~3.2]{DV} in this class.

\section{A logarithmic lifting criterion}\label{logsection}

We now prove Theorem~\ref{criterion}. We may
assume $k$ algebraically closed. Scalar extension commutes with
all finite intersections, duals and homology in \eqref{hyp}, and
the coefficient of any specified product is defined over the
original field. When $n=1$, any one label gives \eqref{cert},
so assume $n\ge2$. Write $d=n-1$.

\subsection{The compactification}
Identify $\Pj^{d}$ with $\Pj(V)$ and let $X$ be the maximal
wonderful model of its coordinate hyperplane arrangement. Denote
the boundary by $D$ and the pullback of a hyperplane by $H$.
We use the following facts about this model
\cite{DP,BEST,Liu}. It is smooth and projective. Its reduced
boundary has simple normal crossings, with components $E_F$ for
the nonempty proper flats. In the iterated blowup description the
centers are the proper intersections of codimension at least two,
in order of increasing dimension. The hyperplanes themselves
contribute their strict transforms. For parallel labels the
corresponding hyperplane occurs once in the reduced boundary.
We have
\begin{align}
 K_X+D&\sim -nH+\sum_F r(F)E_F, \label{canon}\\
 \operatorname{div}(L_e)&=\sum_{F\ni e}E_F. \label{pull}
\end{align}
Here $L_e$ is a section of $\OO_X(H)$. At the generic point of
the center for $F$ the earlier blowups have no effect. The
Jacobian contributes order $r(F)-1$, and a containing hyperplane
pulls back with multiplicity one. This gives both formulas.

Liu's Theorem~A \cite{Liu}, valid over arbitrary fields, gives
\begin{equation}\label{liu}
 H^q(X,\Omega_X^a(\log D))=0\qquad(q>0)
\end{equation}
and describes the global sections by the reduced Orlik--Solomon
algebra. In particular global top logarithmic forms are spanned
by wedges
\[
 \bigwedge_{j=1}^{d}\dlog(L_{e_j}/L_{e_0})
\]
for distinct labels. This follows also by using a fixed reference
label for the degree-one generators.

Write $\TT=T_X(-\log D)=(\DL)^\vee$ and $C=\sum_F c_F E_F$.
\begin{proposition}\label{lift}
Under \eqref{weights}, suppose
\begin{equation}\label{needed}
 H^{i+1}(X,\textstyle\bigwedge^i\TT\otimes\OO_X(C))=0
 \qquad(1\le i\le d-1).
\end{equation}
Then \eqref{cert} holds for some basis $I$.
\end{proposition}

\begin{proof}
Use the absolute Frobenius $\mathfrak f$ and put
\[
 M=\sum_F B(F)E_F,\qquad
 N=\sum_F\lceil B(F)/p\rceil E_F .
\]
The section $G=\prod_e L_e^{B_e}$ has divisor $M$ and degree
$pn$ by \eqref{pull} and \eqref{weights}. Consider the
Frobenius pushforward of the complex with terms
\[
 \Omega_X^a(\log D)(pnH-M).
\]
The differential before pushforward is the ordinary exterior
derivative on meromorphic forms in a local Frobenius frame of
$\OO_X(pnH)$. Such frames have transition functions that are
$p$th powers. The prescribed orders are preserved because
differentiating a monomial in boundary equations introduces only
logarithmic factors. Call the pushed-forward terms $K^a$.

By logarithmic Cartier theory the cohomology sheaves are
\begin{equation}\label{cart}
 \mathcal H^a(K^\bullet)\simeq
 \Omega_X^a(\log D)(nH-N).
\end{equation}
We recall the rounding argument
\cite[Theorem~4.12, Remark~4.16 and Lemma~4.26]{Mus}.
After taking out the Frobenius pullback of $\OO_X(nH-N)$
the remaining twist is $pN-M$, with coefficients in $[0,p-1]$.
Adding one allowed pole order $j$ in this range, $1\le j<p$,
gives a locally contractible quotient complex. In a logarithmic frame
with this component given by $z=0$, the Lie derivative of
$z\partial_z$ acts on that quotient by $-j$. Cartan's formula
gives the contraction after division by $-j$. Thus the untwisted
logarithmic complex includes by a quasi-isomorphism. Apply the
Cartier isomorphism and the projection formula. The absolute
Frobenius convention includes the inverse Frobenius on coefficients.

By \eqref{canon} and exterior pairing, the right side of
\eqref{cart} is
\[
 \textstyle\bigwedge^{d-a}\TT\otimes\OO_X(C).
\]
All the $K^a$ have zero higher cohomology by \eqref{liu}, since
$pnH-M$ is principal and Frobenius is finite. We claim
\[
 H^0(X,K^d)\longrightarrow
 H^0(X,\mathcal H^d(K^\bullet))
 \quad\text{is onto}.
\]
Write $Z^a$ and $R^a$ for the cycles and boundaries. Starting
with $R^0=0$, assume $H^{d-a+1}(X,R^a)=0$ for $a<d$.
The exact sequence of cycles modulo boundaries and \eqref{needed}
give $H^{d-a+1}(X,Z^a)=0$, using dimension for $a=0$.
The sequence $0\to Z^a\to K^a\to R^{a+1}\to0$ then gives
$H^{d-a}(X,R^{a+1})=0$. This proves $H^1(X,R^d)=0$, as required.

Let
\[
 \omega=\sum_{j=1}^n(-1)^{j-1}x_j\,
 dx_1\wedge\cdots\wedge\wh{dx_j}\wedge\cdots\wedge dx_n .
\]
As a section of $\Omega_X^d(\log D)(nH)$ its order in the
logarithmic frame on $E_F$ is $r(F)$. Since $c_F\ge0$, it
defines a nonzero section of \eqref{cart} in degree $d$.
Lift this section by the preceding surjection.
Multiplication by $G$ identifies the global top source before
pushforward with the space of global logarithmic top forms.
The lift is therefore a linear combination of
\[
 G\bigwedge_{j=1}^d\dlog(L_{e_j}/L_{e_0})
 =\pm\det(L_{e_0},\ldots,L_{e_d})
     \prod_{e\in E} L_e^{B_e-\one_I(e)}\,\omega ,
\]
where $I=\{e_0,\ldots,e_d\}$. The identity follows by changing linear coordinates in $\omega$,
or by expanding the wedge. A nonzero summand requires $I$ to be a
basis.

For a homogeneous polynomial $P$ of degree $n(p-1)$, Cartier on
$P\omega$ on the chart $x_n=1$ selects exactly the coefficient of
$x^{(p-1)\one}$, up to taking its $p$th root. Indeed each of the
first $d$ exponents must be $p-1$ modulo $p$, and increasing any
one by $p$ would exceed the total degree. This calculation can
be performed on the dense open complement, where there are no
boundary twists. The lift has nonzero image, so at least one
summand gives \eqref{cert}.
\end{proof}

\section{Weights on the permutohedral variety}\label{toric}

We now calculate the part of the cohomology needed for
Proposition~\ref{lift}. All vector bundles in this section are on
the permutohedral variety $Y$ on the ground set $E$, unless
restricted to $X$. We recall the conventions, since both the
sign of a ray and the direction of an inclusion enter the calculation.

\subsection{Tautological bundles}
The dense torus is $(k^\times)^E/k^\times$. The rays in its fan
are the classes of $\one_A$ in $\ZZ^E/\ZZ\one$ for
$A\in\mathcal B$. Cones are indexed by chains of such sets.
Let $Y_A$ denote the divisor of the corresponding ray and put
\[
 \mathcal L=\OO_Y\left(\sum_{A\in\mathcal B}c_A Y_A\right).
\]
The arrangement compactification $X$ is the closure of the
projective arrangement complement in $Y$. The restriction of
$\mathcal L$ is $\OO_X(C)$. Indeed the boundary divisors that
meet $X$ correspond to flats, and their restrictions are $E_F$
with multiplicity one. This description also follows from
\eqref{pull}. The valuations of the torus characters $t_j/t_l$
on $E_F$ are $\one_F(j)-\one_F(l)$, giving the primitive ray
$\one_F$. A nonzero restriction of an effective toric boundary
divisor must contain some boundary component in its support.

Put $W=k^E$. We use the exact sequence
\begin{equation}\label{seq}
 0\longrightarrow\SSS\longrightarrow W\otimes\OO_Y
 \longrightarrow\QQ\longrightarrow0
\end{equation}
of tautological bundles for $V$. Over a torus point $t$ the
subbundle has fibre $t^{-1}V$, with multiplication coordinatewise.
The dual quotient is the subbundle with fibre $tU$.
By \cite[Propositions~2.5 and 2.8, Corollary~2.9]{Liu},
the image of $\one$ in $\QQ$ cuts out $X$ regularly, and
\[
 0\longrightarrow\OO_X\xrightarrow{\one}
 \SSS|_X\longrightarrow\TT\longrightarrow0 .
\]
This last sequence splits by any coordinate projection.
One can see the transversality in this description on each torus
orbit. At a zero of the section, translate the point by
$1+\epsilon v$ with $\epsilon^2=0$ and identify the new quotient
with the old one by multiplication by $1+\epsilon v$.
The section then differentiates to the class of $v$, so its
derivative along the orbit is onto.
These facts use the loopless hypothesis, ensured here by
$L_e\ne0$ for all $e$.

\subsection{A complex for a fixed weight}
Use moving frames $t^{-1}v$ for $v\in V$ and $tu$ for $u\in U$.
A weight component consists of sections in such frames times a
Laurent monomial $t^z$ with $z\in\ZZ^E$. The sum $z(E)$ is forced
by independence of the choice of representative $t$ modulo common
scaling. We call $z$ the weight, so this convention records the
exponent on the section evaluated at $t$. The trivialization
of $\mathcal L$ on the torus uses the rational section $1$.
Equivalently the covering torus acts on $W$ by $t^{-1}$ and
on $W^\vee$ by $t$. In our exponent convention the constant
coordinate sections $e_j$ and $e_j^\vee$ have opposite weights
$\one_{\{j\}}$ and $-\one_{\{j\}}$. On invariant affine charts
the sections split as sums of weight spaces, also in positive
characteristic.

\begin{lemma}\label{cech}
For any tensor product of exterior or symmetric powers of the
bundles in \eqref{seq} and their duals, twisted by $\mathcal L$,
fix a weight $z$. Write $P$ for the coefficient space at this
weight on the torus and $G_A\subseteq P$ for the subspace extending
over the generic point of $Y_A$. Then the dual of the weight-$z$
cohomology in degree $s$ is the homology in degree $s$ of the
augmented flag complex with degree zero $P^\vee$ and terms
$\bigcap_{A\text{ in the flag}}G_A^\perp$ for flags in $\mathcal B$
of length $s$.
\end{lemma}

\begin{proof}
On a cone the coefficient space of regular sections is the
intersection of the $G_A$ for its rays, by normality and local
freeness. They are simultaneous coordinate subspaces on this cone.
Here is an explicit verification. Write $V_A$ for the span in
$V^\vee$ of coordinates indexed by $A$, and similarly for $U_A$.
In a basis of $V$ adapted to $V[A^c]$, the orders in the moving
frame of $\SSS$ at $Y_A$ are zero for the vectors in $V[A^c]$
and $-1$ for the remaining vectors. The analogous orders for
$\QQ^\vee$ are $1$ on $U[A]$ and zero on the remaining vectors.
To check the assertion, specialize $t_e$ to a parameter on $A$
and to $1$ elsewhere. After removal of the indicated powers the
leading vectors are independent, by independence of the images
in the coordinate projections. Torus translation gives the same
test at the generic point. Dual frames have opposite orders.
Along a chain both families of subspaces are flags, so choose
adapted bases separately. Induced monomial or wedge bases now
give the assertion for the stated bundles.

On each cone with set of rays $\sigma$ the intersection has
a resolution
\[
 P\ \longrightarrow\ \bigoplus_{A\in\sigma} P/G_A
 \ \longrightarrow\
 \bigoplus_{\substack{A,B\in\sigma\\A\subsetneq B}}
 P/(G_A+G_B)\ \longrightarrow\ \cdots
\]
with $P$ in degree zero. For a single basis vector this is the
augmented cochain complex of the simplex on the rays where it
fails to extend. If there is no such ray, the basis vector occurs
only in degree zero. These resolutions are compatible with
restriction to faces by projecting to the retained summands.
Use them in the \v Cech complex for the affine charts of maximal
cones, whose intersections are affine. For a fixed face the maximal
cones containing it give a simplex in the \v Cech indices, with
constant coefficients the indicated quotient. Taking cohomology
in this direction leaves one copy of the quotient per face,
including the empty face. Dualizing gives the assertion.
\end{proof}

\subsection{The exterior powers}
For nonnegative $a,b$ put
\[
 \GG_{ab}=\textstyle\bigwedge^a\SSS\otimes
 \bigwedge^b\QQ^\vee\otimes\mathcal L.
\]
\begin{lemma}\label{sign}
All cohomology of $\GG_{ab}$ is zero unless $a=b$, and for
$a=b$ it is concentrated in weight zero.
\end{lemma}
\begin{proof}
The weights satisfy $z(E)=a-b$. The dual coefficient space is
$\bigwedge^a V^\vee\otimes\bigwedge^b U^\vee$. For a ray $A$
take adapted bases and let $h,j$ count the factors in $V_A$ and
$U_{A^c}$, respectively, of a dual basis tensor. The corresponding
section has order
\[
 z(A)+c_A-h+b-j .
\]
Thus $G_A^\perp$ is spanned by tensors on which
\begin{equation}\label{height}
  r(A)-B(A)/p+z(A)-h+b-j<0.
\end{equation}
This uses the fact that the remaining terms added to $\delta(A)$
are integers. Call the expression on the left the height.
Its value is zero at $\varnothing$ and $E$.

For $e\notin A$ compare $A$ and $A+e$ in common adapted bases.
If $r$ increases, $h$ increases by at most one and $j$ does not
change. If $r$ stays constant, $h$ does not change and $j$ drops
by at most one. This follows from
$\dim U_{A^c}=m-n-|A|+r(A)$ and the use of exterior powers.
Thus the change in height is $z_e-B_e/p$ or $1+z_e-B_e/p$.

Suppose $z_e>0$. The height increases strictly on adding $e$.
Consequently $G_{A+e}^\perp\subseteq G_A^\perp$.
The space for $\{e\}$ is zero and the space for $E-e$ is the
whole dual coefficient space. Omit sets with zero coefficient
space. The map $A\mapsto A-e$ on the remaining sets enlarges the
coefficient spaces. It is bounded above by both the identity and
the constant map to $E-e$. The prism argument of Lemma~\ref{cycred}
gives a chain homotopy equivalence to the augmented complex on
that single vertex, which is exact. For $z_e<0$ the height
decreases strictly. Use $A\mapsto A+e$, now bounded below by the
identity and the constant map to $\{e\}$. This proves the claim
for every nonzero $z$, and $z=0$ requires $a=b$.
\end{proof}

\section{From the flag complexes to Cartier lifting}\label{bridge}

\begin{proposition}\label{bridgeprop}
For $0\le i\le n-2$ and $s\ge0$ there is an isomorphism
\begin{equation}\label{bridgeeq}
 H_s(C_i(\mathcal Z))^\vee \ \simeq\
 H^s\bigl(X,\Sym^i(\QQ|_X)\otimes\OO_X(C)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Consider the bundle
\[
 \mathcal P_i=\Sym^i\QQ\otimes\Sym^i\SSS^\vee\otimes\mathcal L
\]
on $Y$. In weight zero, the dual coefficient space is $P_i$.
If $h$ factors lie in $U[A]$ and $j$ factors in $V[A^c]$,
the section order in the corresponding frame is
$c_A-h+i-j$. Its negativity is precisely \eqref{count}. Hence
Lemma~\ref{cech} identifies the weight-zero part of $H^s(Y,\mathcal P_i)$
with the dual of $H_s(C_i(\mathcal B))$. Lemma~\ref{cycred}
replaces $\mathcal B$ by $\mathcal Z$.

We compare two resolutions to obtain \eqref{bridgeeq}. The
degree-$i$ pieces of the Koszul resolutions for the two quotient
bundles $\QQ$ and $\SSS^\vee$ in \eqref{seq} and its dual give
a tensor product resolution of $\mathcal P_i$. Its term in
bidegree $(-a,-b)$ is
\begin{equation}\label{leftterm}
 \GG_{ab}\otimes\Sym^{i-a} W\otimes\Sym^{i-b}W^\vee,
 \qquad 0\le a,b\le i .
\end{equation}
These resolutions are exact by local splitting and the usual
Koszul resolution of the ideal of a coordinate subspace in a
polynomial ring. In particular no inverse factorials are used.
For the right side of \eqref{bridgeeq}, resolve $\Sym^i\QQ$ in
the same way and use the Koszul resolution of $\OO_X$ from the
section $\one$ of $\QQ$. The terms are now
\begin{equation}\label{rightterm}
 \GG_{ab}\otimes\Sym^{i-a} W,\qquad
 0\le a\le i,\quad 0\le b\le m-n.
\end{equation}
As usual, exterior powers beyond the rank are zero.

Evaluation at $\one$ on the last factor in \eqref{leftterm}
gives a map of complexes from the first resolution to the second.
In the second direction the differential multiplies by a linear
form on the first side and contracts with the image of $\one$
on the second, so this is a chain map. Take the weight-zero part
of the first \v Cech double complex before applying the map. We
do not require evaluation at $\one$ to be equivariant.

Take sheaf cohomology of each term first. By Lemma~\ref{sign}
both sides have only $a=b$, and the cohomology of $\GG_{aa}$
has weight zero. The weight-zero part of
$\Sym^{i-a}W\otimes\Sym^{i-a}W^\vee$ has basis
\[
 e^\lambda\otimes(e^\vee)^\lambda,\qquad |\lambda|=i-a,
\]
in the coordinate basis. Evaluation sends this basis bijectively
to the monomial basis of $\Sym^{i-a}W$. The two spectral sequences
therefore agree from their first pages. They are bounded and
compute the stated cohomology, which proves the proposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{criterion}]
By \eqref{hyp}, Proposition~\ref{bridgeprop}, and $\dim X=d$, for
$0\le i\le n-2$ we have the vanishing
\[
 H^s(X,\Sym^i(\QQ|_X)(C))=0 \qquad (1\le s\le d-i).
\]
For $1\le l\le d-1$, the exterior power of the kernel in
\eqref{seq}, restricted to $X$, has a resolution to the right
whose term in degree $j$, $0\le j\le l$, is
\[
 \textstyle\bigwedge^{l-j}W\otimes\Sym^j(\QQ|_X)(C).
\]
Its degree-zero cohomology sheaf is
$\bigwedge^l(\SSS|_X)(C)$, and all higher cohomology sheaves
vanish, again by local splitting and exactness of the homogeneous
Koszul complex. In total degree $l+1$, the sheaf cohomology of
the term in degree $j$ would occur in degree $l+1-j$, which is
between $1$ and $d-j$. All these groups vanish. This proves
\eqref{needed} because $\TT$ is a direct summand of $\SSS|_X$.
Proposition~\ref{lift} proves \eqref{cert} and completes the proof.
\end{proof}

\section{Examples and limitations}

\begin{example}\label{blocks}
Over a field of characteristic at least five take a block diagonal
matrix with any number of blocks
\[
 \begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
The matroid on the four labels of a block is uniform of rank two.
Its only cyclic flats are the empty and full sets, so the cyclic
flats of the direct sum are exactly the unions of blocks. The
coordinate forms are a fundamental basis. The cyclic width is
unbounded in this family and the permanent of the original matrix
is zero. Repeating the first row of every block gives permanent
$2^l$ for $l$ blocks.
\end{example}

\begin{example}\label{twotri}
For a case of width two without a fundamental basis, consider
\[
 A=\begin{pmatrix}1&1&0\\1&-1&1\\2&-2&1\end{pmatrix}
 \quad\text{over }\F_5.
\]
Label the coordinate forms $1,2,3$ and the rows $4,5,6$.
The first two coordinates of rows $5,6$ are proportional, so
$\{3,5,6\}$ is dependent, as is $\{1,2,4\}$. Each is a triple
of distinct points on a projective line and neither line contains
any point of the other triple. Hence these are the only nonempty
proper cyclic flats. A fundamental basis would need two labels
from each. Here $\det A=2$ and $\per A=0$ in $\F_5$.
Taking $S=J=\{1\}$ gives complementary determinant $1$ and
coefficient $3$ in \eqref{pair}. Taking rows $1,1,3$ in the
original row indexing gives permanent $2$.
\end{example}

\begin{example}\label{k4}
The homology test can also apply when the common bases in
Proposition~\ref{coord} do not exist. Over $\F_5$ take
\[
 A=\begin{pmatrix}1&1&0\\1&1&1\\0&1&1\end{pmatrix}.
\]
The labels are differences of vertex values on the six edges of
the complete graph on four vertices. Indeed take vertex values
$0,x_1,x_1+x_2,x_1+x_2+x_3$. The three consecutive differences
are the coordinate forms and the other three differences are the
rows. The nonempty proper cyclic flats are the four triangles.
For each such $F$, the space $U[F]$ is the line of the triangle
relation and $V[F^c]$ is the line of the cut separating the
remaining vertex. The four distinct relation lines cannot all be
coordinate lines in a three-dimensional space.

Each triangle contains one or two coordinate forms. Its weight
sum is $7$ or $8$ and $c_F=0$. For $i=0$ all $D_i(F)$ vanish.
For $i=1$ each is the tensor product of the two lines above.
These four tensor lines have direct sum. Project on an edge
coordinate of the first factor in any relation. Only the two
triangles containing that edge contribute, and their cut lines
in the second factor are distinct. Both coefficients must be zero.
Vary the edge to conclude. There are no flags of length two in
$\mathcal Z$, and no larger $i$ is required in \eqref{hyp}.
\end{example}

The ancillary program \texttt{cyclic\_check.py} tests the examples
over $\F_5$, repeats the block and graph tests over $\F_7$, and
includes a four-dimensional example with nontrivial
flag differentials. It computes the coefficients, repeated-row
permanents and affine avoidance separately. No numerical computation
is required in the proofs.

For a fixed representation the test \eqref{hyp} uses only finite
linear algebra over its field of definition. One can compute
$U[F]$ and $V[F^c]$ by elimination and use the duals of symmetric
power transition matrices to express the terms of \eqref{count}
in a fixed basis. The criterion makes no assertion about the
efficiency of this procedure. In particular the number of cyclic
flats and the dimensions of the divided powers can both be large.

For general matrices the bases for a single flag used in
Lemma~\ref{cech} can vary with the flag. The decomposition in
Proposition~\ref{coord} needs bases for the entire collection.
The example of the complete graph shows that these requirements
differ. A proof of \eqref{hyp} for all pairs of bases would give
the affine avoidance conclusion in all prime fields of order at
least five. The converse is not used. Nonzero homology by itself
would give no counterexample to the original problem.

\end{document}